\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\newtheorem{corollary}[lemma]{Corollary}

\numberwithin{equation}{section}

\allowdisplaybreaks[1]
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\ct}{\operatorname{CT}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\St}[2]{\left\{\begin{smallmatrix}#1\\#2\end{smallmatrix}\right\}}
\newcommand{\Er}{\mathcal E_{r,p}}
\newcommand{\Rp}{\Z_{(p)}}

\title[Alternating Franel moments]{Alternating Franel moments at arbitrary weights and deformed reciprocal sums}
\date{December 29, 2026}
\hypersetup{pdftitle={Alternating Franel moments at arbitrary weights and deformed reciprocal sums},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We give an explicit odd integer for the positive alternating Franel moments in the last prediction of Zhi-Wei Sun's Remark~1.1. We determine the correction when the exponent reaches the prime and give a formula modulo the sixth power of the prime for every nonnegative exponent. An exact identity at the singular point reduces all the moments to three endpoint values. Diagonal extraction then evaluates the unweighted endpoint at any prescribed precision. For a rational deformation of the Franel numbers, we compute the first two reciprocal moments coefficientwise and determine the exceptional Taylor indices. We also evaluate the next digit at the undeformed parameter and construct integral polynomials for reflected Taylor indices.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
For an integer $n\ge0$, a prime $p$ and an integer $r\ge0$ put
\[
 f_n=\sum_{k=0}^n\binom nk^3,\qquad S_r(p)=\sum_{n=0}^{p-1}(-1)^nn^rf_n,
 \qquad 0^0=1.
\]
Let $\chi(m)$ be $0,1,-1$ according as $m$ is congruent to $0,1,2$ modulo three.
Sun \cite[Theorem~1.1 and Remark~1.1]{Sun} gave the residues of the first five $S_r(p)$ modulo $p^2$ for $p>3$. Their multiples of $\chi(p)$ are
\[
 1,\quad -2/3,\quad 10/27,\quad -10/81,\quad -14/243.
\]
He predicted an odd numerator after normalizing the positive moments by $3^{2r-1}/2$ whenever $p>\max(3,r)$. His remark includes several other questions. We address its final prediction, together with the effect of letting $r$ reach and exceed $p$.

Guo \cite[Theorem~1.2]{Guo} proved a congruence modulo $p^5$ for $3S_1(p)+2S_0(p)$. Mao \cite[Theorem~1.2]{Mao} determined $S_0(p)$ modulo $p^3$. One difficulty at higher precision is that two terms survive after the recurrence for $f_n$ is truncated. We retain both in the differential equation and use Pan's endpoint congruence \cite[Corollary~1.2]{Pan} to simplify their contribution. We distinguish these sums from the specializations with the summand $\binom nk^3(-8)^k$ in \cite{PM} and the central-binomial transform in \cite[\S7.7]{Periods}. Blanco G\'omez \cite{BG} reports a dilation congruence comparing unweighted alternating sums at lengths $pn$ and $n$ for arbitrary $n$. The issue here is the dependence on the weight at length $p$, including the cutoff at $r=p$.

\subsection{Main results}
Write $\St rj$ for the Stirling numbers of the second kind, defined by
$x^r=\sum_{j=0}^r \St rj x(x-1)\cdots(x-j+1)$, with empty product one.
We use the binomial transform $Q_j$ studied by Zhi-Hong Sun \cite[\S3]{ZHS} and its Stirling transform. Define
\[
 Q_j=\sum_{k=0}^j\binom jk(-8)^{j-k}f_k,\quad
 M_r=\sum_{j=0}^r j!\St rj \frac{Q_j}{9^j},\quad
 \Er X=\sum_{j=0}^{\min(r,p-1)} j!\St rj X_j.
\]
Set $M_{r,p}=\Er(Q_j/9^j)$. Congruences of rationals are in the localization $\Rp$ at $p$. All sums with empty index sets are zero.

\begin{introtheorem}[The leading constants and the cutoff]\label{A}
For every $r\ge1$ the number
\[
 a_r=\frac{3^{2r-1}}{2}M_r=\frac16\sum_{j=1}^r9^{r-j}j!\St rj Q_j
 \quad\text{belongs to }2\Z+1.
\]
For each prime $p>3$ and every integer $r\ge0$,
\begin{align}
 S_r(p)&\equiv\chi(p)M_{r,p}\pmod {p^2},\label{Am}\\
 M_{r,p}&\equiv M_r-\frac{2p}{3}
 \sum_{\substack{l\ge0\\p+l(p-1)\le r}}M_{r-p-l(p-1)}\pmod{p^2}.\label{Ac}
\end{align}
In particular,
\[
 S_r(p)\equiv\chi(p)\frac{2a_r}{3^{2r-1}}\pmod {p^2}\quad(1\le r<p),
 \qquad
 S_p(p)-\chi(p)M_p\equiv-\frac{2p}{3}\chi(p)\pmod {p^2}.
\]
\end{introtheorem}
The first six $a_r$ are $-1,5,-15,-63,1449,-9135$. The proof in \S\ref{sec:weights} isolates a single block of Stirling coefficients that causes the change at $p$.

To specify higher digits, write $\binom Uk=U(U-1)\cdots(U-k+1)/k!$ for an indeterminate $U$. Define two sequences $A_j(U),L_j(U)$ by $X_{-1}=X_0=0$ and
\begin{equation}\label{operator}
\begin{aligned}
 \mathcal R_k(X)&=9(k+1)^2X_{k+1}+(17k(k+1)+6)X_k+8k^2X_{k-1},\\
 \mathcal R_k(A)&=\binom{U-1}k,\qquad \mathcal R_k(L)=\binom Uk\qquad(k\ge0).
\end{aligned}
\end{equation}
Use $\mathcal A_{r,p}=\Er(A_j(p))$ and $\mathcal L_{r,p}=\Er(L_j(p))$.
The Bernoulli polynomials are defined by $\sum_{j\ge0} B_j(x)u^j/j!=u e^{xu}/(e^u-1)$ and $B_j=B_j(0)$. In particular $B_1=-1/2$.

For $i\ge1$ put $H_i(U)=\prod_{b=1}^{i-1}(1-U/b)$, and for $d\ge0$ put
\begin{equation}\label{gen}
 E_d(t)=[U^d]\frac{(1+t)^U}{1+t+t^2}
 \sum_{i,j\ge1}\frac{H_i(U)H_j(U)t^{\max(i,j)}}{ij(1+t)^{|i-j|}}.
\end{equation}
Only $i,j\le n$ enter $[t^n]$, so the expression before extraction lies in $\Q[U][[t]]$. In particular, $E_d$ is independent of $p$.
For $a\ge1$ write
\[
 Z_{p,a}=\chi(p)+p^2\sum_{d=0}^{a-1}p^d[t^{p-1}]E_d(t).
\]
\begin{introtheorem}[Endpoint formula]\label{B}
For every prime $p>3$, $a\ge1$ and $r\ge0$, with $A=\mathcal A_{r,p}$ and $L=\mathcal L_{r,p}$, one has
\begin{align}
 S_r(p)&=M_{r,p}S_0(p)+p^2(-f_p A+8f_{p-1}L),\label{exact}\\
 S_0(p)&\equiv Z_{p,a}\pmod{p^{a+2}}.\label{absolute}
\end{align}
In particular the following congruence holds modulo $p^6$.
\begin{equation}\label{six}
 S_r(p)\equiv M_{r,p} Z_{p,4}+p^2(-2A+8^p L)
              +p^5 B_{p-3}\cdot(-A/2+5L).
\end{equation}
\end{introtheorem}
Sections~\ref{sec:rec} and \ref{sec:end} prove these statements. The coefficient formula uses finite rational sums. Its value is that the same $E_d$ work for all weights and all primes. We make no complexity claim for the extraction.

For $n\ge0$ define an even rational function of $t$ by
\[
 \mathcal D_n(t^2)=\sum_{k=0}^n\binom nk^2
       \frac{n!}{(1-t)_k(1+t)_{n-k}},\qquad (b)_k=\prod_{i=0}^{k-1}(b+i).
\]
Exchanging $k$ and $n-k$ proves evenness. Write $T=t^2$ and $d_{n,s}=[T^s]\mathcal D_n(T)$. If $n<p$ all coefficients belong to $\Rp$, and $d_{n,0}=f_n$.

\begin{introtheorem}[Deformed reciprocal moments]\label{C}
Let $p$ be an odd prime and $h=(p-1)/2$. Coefficientwise in $\Rp[[T]]$,
\begin{align}
 \sum_{n=1}^{p-1}\frac{(-1)^n}{n}\mathcal D_n(T)&\equiv
    p\frac{T^{h-1}}{(1-T^h)^2}\pmod{p^2},\label{a-one}\\
 \sum_{n=1}^{p-1}\frac{(-1)^n}{n^2}\mathcal D_n(T)&\equiv
    -\frac{T^{h-1}}{1-T^h}\pmod p.\label{a-two}
\end{align}
For $p>3$ the constant coefficients satisfy
\begin{align}
 \sum_{n=1}^{p-1}\frac{(-1)^n f_n}{n}&\equiv-\frac{13}{6}p^2B_{p-3}\pmod{p^3},\label{first}\\
 \sum_{n=1}^{p-1}\frac{(-1)^n f_n}{n^2}&\equiv\frac76pB_{p-3}\pmod{p^2}.\label{second}
\end{align}
\end{introtheorem}
For $s=h-1+lh$, $l\ge0$, the two residues in \eqref{a-one} and \eqref{a-two} are $p(l+1)$ and $-1$. All other coefficients vanish at the respective precisions. At $p=3$ every index is exceptional. For $p>3$ the constant terms recover \cite[Theorem~1.1, (1.9)--(1.10)]{Sun} before the extra digit is taken. See \S\S\ref{sec:deform}--\ref{sec:harm} for the proofs.

The same rational function gives a second description at any fixed precision. For $r\ge1$ put
\[
 K_r(X)=-\sum_{n=1}^{2r}\frac{X^n}{n}
  \sum_{k,i=0}^n(-1)^{i-k}\binom nk^2\binom ni(i-k)^{2r}.
\]
\begin{introtheorem}[Reflected Taylor indices]\label{D}
For every integer $r\ge1$, $K_r\in\Z[X]$. Let $p$ be an odd prime with $2r<p$ and $a\ge1$. For every $s\ge0$ satisfying $s\equiv-r\pmod{p^{a-1}(p-1)/2}$, one has
\[
 \sum_{n=1}^{p-1}\frac{d_{n,s}}n X^n\equiv K_r(X)\pmod{p^a\Rp[X]}.
\]
\end{introtheorem}
The proof in \S\ref{sec:ref} also gives a generating function which explains the common root $X=-1$.

\section{Proof strategy and dependencies}
The two methods separate at the outset. For polynomial weights, the singular point $z=-1$ turns a second order equation into a recursion determined by one initial value. Truncation contributes a source with two explicit coefficients. For reciprocal weights, a finite binomial transform separates the complete inner sums from a short upper range.
\begin{center}
\begin{tikzpicture}[font=\small, node distance=7mm and 5mm,
 stagebox/.style={draw,rounded corners=1mm,align=center,text width=38mm,inner sep=4pt},
 ext/.style={stagebox,dashed,draw=citeblue},mainoutline/.style={stagebox,thick,fill=black!6},
 arr/.style={-{Stealth[length=1.8mm]}}]
\node[stagebox] (f) {Recurrence\\Lemma~\ref{lem:rec}};
\node[stagebox,right=of f] (diag) {Diagonal identity\\Lemma~\ref{lem:diag}};
\node[ext,right=of diag] (pan) {Pan \cite[(1.6)]{Pan}\\endpoint at $p-1$};
\node[stagebox,below=of f] (local) {Local equation\\Lemma~\ref{lem:loc}};
\node[stagebox,below=of diag] (comb) {Truncations\\\eqref{exact}, \eqref{absolute}};
\node[stagebox,below=of pan] (ep) {Endpoint residues\\Lemma~\ref{lem:ep}};
\node[mainoutline,below=of local] (a) {Theorem~\ref{A}\\Stirling correction};
\node[mainoutline,right=of a] (b) {Theorem~\ref{B}\\six digits};
\node[ext,right=of b] (mao) {Mao \cite[Thm.~1.2]{Mao}\\unweighted sum};
\node[stagebox,below=of b] (app) {Third digit\\Corollary~\ref{cor:three}};
\draw[arr] (f)--(local);
\draw[arr] (comb)--(a);
\draw[arr] (local)--(comb);
\draw[arr] (diag)--(comb);
\draw[arr] (comb)--(b);
\draw[arr] (pan)--(ep);
\draw[arr] (ep)--(b);
\draw[arr] (b)--(app);
\draw[arr] (mao)--(app);
\end{tikzpicture}

\medskip
\begin{tikzpicture}[font=\small, node distance=7mm and 5mm,
 stagebox/.style={draw,rounded corners=1mm,align=center,text width=38mm,inner sep=4pt},
 mainoutline/.style={stagebox,thick,fill=black!6}, arr/.style={-{Stealth[length=1.8mm]}}]
\node[stagebox] (pf) {Partial fractions\\Lemma~\ref{lem:mac}};
\node[stagebox,right=of pf] (tail) {Upper range\\Lemma~\ref{a-tail}};
\node[stagebox,right=of tail] (diff) {Harmonic sums\\Lemma~\ref{harm}};
\node[mainoutline,below=of pf] (d) {Theorem~\ref{D}\\reflection};
\node[stagebox,below=of tail] (two) {Complete range\\Lemma~\ref{a-two-variable}};
\node[mainoutline,below=of diff] (c) {Theorem~\ref{C}\\reciprocal weights};
\node[stagebox,below=of d] (values) {Special values\\Corollary~\ref{values}};
\draw[arr](pf)--(tail);
\draw[arr](pf)--(d);
\draw[arr](pf)--(two);
\draw[arr](d)--(values);
\draw[arr](tail)--(c);
\draw[arr](diff)--(c);
\draw[arr](two)--(c);
\end{tikzpicture}
\end{center}
Arrows point from inputs to consequences. Shading marks the main results, and dashed borders indicate external inputs. Lemma~\ref{harm} uses the cubic half sum from the proof of Lemma~\ref{lem:ep}. The Franel recurrence is also recorded in \cite[(1.2)]{Sun}. We include a derivation.

\section{A finite differential equation}\label{sec:rec}
\begin{lemma}\label{lem:rec}
With $f_{-1}=0$ and $n\ge0$,
\[
 (n+1)^2 f_{n+1}=(7n(n+1)+2)f_n+8n^2 f_{n-1}.
\]
\end{lemma}
\begin{proof}
At $n=0$ this reads $f_1=2$. For $n>0$ abbreviate $\langle g\rangle=\sum_{k=0}^n\binom nk^3g(k)$. Symmetry gives $\langle k\rangle=n f_n/2$ and
\[
 2n^3 f_{n-1}=\langle k^3+(n-k)^3\rangle
 =-n^3 f_n/2+3n\langle k^2\rangle.
\]
Shifting $k$ to $k+1$ in $\binom nk^3(n-k)^3/(k+1)$ yields
$\langle(n-k)^3/(k+1)\rangle=\langle k^2\rangle$. Expand $n-k=(n+1)-(k+1)$ to get
\[
 (n+1)^3\langle 1/(k+1)\rangle
 =2\langle k^2\rangle+(n+1)(3n/2+1)f_n.
\]
In the cube of Pascal's identity the two cross terms have equal sums. Thus
\[
 f_{n+1}=2f_n+6\langle(n-k)/(k+1)\rangle
 =-4f_n+6(n+1)\langle 1/(k+1)\rangle .
\]
Substitution of the two moment equalities proves the recurrence.
\end{proof}

We first work over $\Q$. Let $F(z)=\sum_{n\ge0} f_n z^n$, $P(z)=\sum_{n<p}f_n z^n$, $s(z)=z(1+z)(1-8z)$ and $D_z Y=(sY')'-(8z+2)Y$. The coefficient of $z^m$ in $D_zF$ is the difference of the two sides of Lemma~\ref{lem:rec}. Cutting at $p$ removes the term $p^2 f_p$ in degree $p-1$ and leaves $-8p^2 f_{p-1}$ in degree $p$. Hence
\[
 D_z F=0,\qquad D_zP=p^2(-f_p z^{p-1}-8f_{p-1}z^p).
\]
\begin{lemma}\label{lem:loc}
For any odd prime $p$, the Taylor coefficients of the finite polynomial at $z=-1$ satisfy, for $j\ge0$,
\[
 [x^j]P(-1-x)= S_0(p)Q_j/9^j
             +p^2\big(-f_p A_j(p)+8 f_{p-1}L_j(p)\big).
\]
If $p>3$ and $j<p$, the two polynomials $A_j,L_j$ are in $\Rp[U]$.
\end{lemma}
\begin{proof}
The variable $x=-1-z$ gives the operator
\[
 D_x Y=(\sigma Y')'+(6+8x)Y,\qquad
 \sigma=x(1+x)(9+8x).
\]
Its coefficient at $x^k$ is $\mathcal R_k$ of \eqref{operator} applied to the coefficient sequence. The transformed right side is $p^2(-f_p(1+x)^{p-1}+8f_{p-1}(1+x)^p)$, so the particular solution with zero initial value has the stated coefficients.
For the homogeneous solution set $g=9/(9+8x)$ and $m=x/(9+8x)$. Expanding each term $g m^k$ gives
\[
 gF(m)=\sum_{j\ge0}\frac{x^j}{9^j}
       \sum_{k=0}^j f_k(-8)^{j-k}\binom jk .
\]
Indeed $m'=g^2/9$, $g'=-8g^2/9$ and $s(m)=\sigma(m')^2$. In $D_x(gF(m))$ the coefficient of $F''(m)$ is $g s(m)$. The coefficient of $F'(m)$ is
\[
 2\sigma g'm'+g(\sigma m')'
 =g\big(\sigma' m'+2\sigma m''\big)=g s'(m)
\]
because $2g'/g=m''/m'$. The coefficient of $F(m)$ divided by $g$ equals
\[
 \frac{(\sigma g')'}g+6+8x
 = -8(1+2x)+\frac{64x(1+x)}{9+8x}+6+8x=-2-8m.
\]
Thus $D_x(gF(m))=g(D_zF)(m)=0$. Since the recurrence solves uniquely for each next coefficient, the homogeneous part is $S_0(p)gF(m)$. Through $j<p$ the divisions in \eqref{operator} use only $k!$ and $9(k+1)^2$ with $k\le p-2$, proving the assertion on denominators for $p>3$.
\end{proof}

The left side of the lemma is zero for $j\ge p$. For all $r\ge0$ multiply its first $p$ coefficients by $j!\St rj$ and sum. Since $\sum_{j=0}^n j!\St rj\binom nj=n^r$, this proves \eqref{exact} for every exponent. The truncation avoids any division by $p$ in the two auxiliary sequences even for $r\ge p$.
\section{The diagonal and the two adjacent terms}\label{sec:end}
The next calculation supplies the initial value in Lemma~\ref{lem:loc}. It uses formal series, so the argument imposes no analytic condition at the singularity.

\begin{lemma}\label{lem:diag}
For every odd prime $p$ there is an equality in $\Q$,
\[
 S_0(p)=\chi(p)+p^2\sum_{d\ge0}p^d[t^{p-1}]E_d(t).
\]
The sum is finite and every coefficient $[t^{p-1}]E_d(t)$ belongs to $\Rp$.
\end{lemma}
\begin{proof}
Write $\CT$ for the coefficient of $x^0y^0$. Let $A=(1+x)(1+y)(1+xy)$ and $B=xy+A=(1+x+xy)(1+y+xy)$. Then $f_n=\CT(A/(xy))^n$ by expanding the three binomial powers. Summing the finite geometric series at odd length $p$ gives
\[
 S_0(p)=[x^{p-1}y^{p-1}]A^p/B .
\]
Indeed the constant term of $xy/B$ is zero, since $B(0,0)=1$. To extract the diagonal substitute $y=t/x$ in $B$. For $d\ge0$ one has
\[
 [x^d]\frac1{(1+t+x)(1+t+t/x)}
 =\frac{(-1)^d}{(1+t)^d(1+t+t^2)} .
\]
Expanding both factors geometrically gives a geometric sum with common ratio $t/(1+t)^2$. The coefficient at $x^{-d}$ is $t^d$ times the same expression. Consequently the terms from $x^iy^j$ acquire the factor
$(-1)^{i+j}t^{\max(i,j)}/((1+t)^{|i-j|}(1+t+t^2))$ in the diagonal series. A univariate factor $g(x)$ alone therefore contributes $g(-t/(1+t))/(1+t+t^2)$, and the same applies to $g(y)$.

Split $(1+x)^p(1+y)^p$ as $(1+x)^p+(1+y)^p-1$ plus $((1+x)^p-1)((1+y)^p-1)$. Restoring $(1+t)^p$, the first three terms contribute $[t^{p-1}](2-(1+t)^p)/(1+t+t^2)$. Since $[t^n](1+t+t^2)^{-1}=\chi(n+1)$, the coefficient of the binomial term equals $\sum_{j=0}^{p}\binom pj\chi(p-j)$. The added endpoint has weight $\chi(0)=0$. For a primitive cube root $\zeta$ use $\chi(h)=(\zeta^h-\zeta^{-h})/(\zeta-\zeta^{-1})$ and $1+\zeta^{-1}=-\zeta$. The binomial term is $(-1)^p\chi(2p)=\chi(p)$, so the contribution of the three terms is $\chi(p)$.

In the mixed product both $i,j$ are positive and below $p$ for the desired coefficient. Use
\[
 (-1)^i\binom pi=-\frac p i H_i(p).
\]
The preceding diagonal identity now gives the exact equality
in the lemma.
At degree $p-1$ the denominators contributed by the $H_i$ are prime to $p$. The coefficients of $(1+t)^U$ needed there are $\binom{U}{b}$ with $b<p$, also $p$-integral as polynomials. All powers of the parameter occur in a finite polynomial at this degree. Its terms of degree at least $a$ contribute zero modulo $p^{a+2}$ after multiplication by $p^2$.
\end{proof}

For example, the lower-order terms in \eqref{gen} already recover the unweighted congruence modulo $p^2$ from \cite[(1.5)]{Sun}. At arbitrary precision $p^{a+2}$, one can also compute the two remaining terms in \eqref{exact} by evaluating the following polynomials in $U$ at $p$, discarding powers $U^j$ for $j\ge a$.
\[
 2+U^3\sum_{i=1}^{p-1}\frac{(-1)^{i-1}H_i(U)^3}{i^3},\qquad
 \sum_{i=0}^{p-1}(-1)^i H_{i+1}(U)^3 .
\]
Indeed $\binom pi=(-1)^{i-1}p H_i(p)/i$ for $0<i<p$ and $\binom{p-1}i=(-1)^i H_{i+1}(p)$. The omitted terms are multiplied by $p^2$ in \eqref{exact}. At six digits the following simpler pair of residues suffices.

\begin{lemma}\label{lem:ep}
For $p>3$ prime one has
\[
 f_p\equiv 2+\tfrac12p^3 B_{p-3},\qquad
 f_{p-1}\equiv 8^{p-1}+\tfrac58p^3 B_{p-3}\pmod {p^4}.
\]
\end{lemma}
\begin{proof}
The second formula is Pan's Corollary~1.2, equation (1.6) in \cite{Pan}, specialized to the cubic power. We use it for $p\ge7$. At $p=5$, $f_4=346$ and $8^4+5^4/48\equiv346\pmod{625}$. For the first, the preceding expression for $f_p$ gives
\[
 (f_p-2)/p^3\equiv\sum_{i=1}^{p-1}\frac{(-1)^{i-1}}{i^3}
 \equiv -\frac14\sum_{i=1}^{(p-1)/2}i^{p-4}\pmod p .
\]
In the full sum of $i^{-3}$ the terms $i$ and $p-i$ cancel modulo $p$. Subtracting twice the even part produces the factor $-1/4$.
The Bernoulli generating series gives
$B_m(x+1)-B_m(x)=mx^{m-1}$ by subtraction, and
$B_m(1/2)=(2^{1-m}-1)B_m$ by the identity
$u e^{u/2}/(e^u-1)=u/(e^{u/2}-1)-u/(e^u-1)$.
For $m\le p-2$ the coefficients are $p$-integral by formal inversion of $(e^u-1)/u$ through that degree. Hence the half sum is congruent to
\[
 \frac{B_{p-3}(1/2)-B_{p-3}}{p-3}
 =\frac{2^{4-p}-2}{p-3}B_{p-3}\equiv -2B_{p-3}\pmod p.
\]
This proves the first formula.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{B}]
Lemma~\ref{lem:diag} proves \eqref{absolute}. Insert its value at $a=4$ and the two congruences of Lemma~\ref{lem:ep} into \eqref{exact}. The multiplier of $p^5 B_{p-3}$ becomes $-A/2+8(5/8)L$, giving \eqref{six}.
\end{proof}

\subsection{Two specializations}
If a polynomial weight $\sum h_r n^r$ with $h_r\in\Rp$ satisfies $\sum h_rM_{r,p}=0$, its sixth-digit formula is independent of $Z_{p,4}$. In particular $M_{1,p}=-2/3$ and $A_1=L_1=1/9$ yield
\[
 3S_1(p)+2S_0(p)
 \equiv p^2(8^p-2)/3+\tfrac32p^5B_{p-3}\pmod {p^6}.
\]
Modulo $p^5$ this agrees with \cite[Theorem~1.2]{Guo}. In fact for $w=2^p$,
$(w^3-2)/3-2(w-1)^2=(w-2)^3/3$ and $p\mid w-2$. The unweighted input can also be written compactly through three digits.
\begin{corollary}\label{cor:three}
For $p>3$ prime and $r\ge0$,
\[
 S_r(p)\equiv\chi(p)M_{r,p}
 +p^2\left(\tfrac23B_{p-2}(1/3)M_{r,p}
              -2\mathcal A_{r,p}+8\mathcal L_{r,p}\right)\pmod {p^3}.
\]
\end{corollary}
\begin{proof}
Mao's unweighted theorem \cite[Theorem~1.2]{Mao} for this prime range is $S_0(p)\equiv\chi(p)+\tfrac23p^2B_{p-2}(1/3)\pmod{p^3}$. Use \eqref{exact} and $(f_p,f_{p-1})\equiv(2,1)\pmod p$.
\end{proof}

\section{The first missing Stirling block}\label{sec:weights}
\begin{proof}[Proof of Theorem~\ref{A}]
For $k\ge1$ reduction of the binomial cubes modulo two and three gives $f_k\equiv2^k$ for both moduli. Thus $Q_j$ is even for every $j>0$, and
$Q_j\equiv\sum_k\binom jk 2^k=3^j\equiv0\pmod3$ since $-8\equiv1\pmod3$. Hence $6\mid Q_j$ for $j>0$. In $a_r$ every term with $j\ge2$ is even after division by six, and the first term is $-9^{r-1}$ because $Q_1=-6$ and $\St r1=1$. This proves the oddness assertion. Equation \eqref{Am} follows from \eqref{exact} and Lemma~\ref{lem:diag} by reduction modulo $p^2$.

For $r\ge p$, terms $j\ge2p$ of $M_r$ vanish modulo $p^2$ by the factorial. For $0\le t<p$ the congruence
$(1+X)^{p+t}\equiv(1+X^p)(1+X)^t\pmod p$ gives $f_{p+t}\equiv2f_t\pmod p$ by cubing coefficients and summing. In the binomial transform, the indices $i$ and $p+i$, $0\le i\le t$, now give
\[
 Q_{p+t}\equiv((-8)^p+2)Q_t\equiv-6Q_t\pmod p.
\]
Furthermore $(p+t)!/p\equiv-t!\pmod p$ since the units other than $\pm1$ cancel in inverse pairs in $(p-1)!$. Combining gives
\[
 M_r-M_{r,p}\equiv \frac{2p}3
 \sum_{t=0}^{p-1} t!\St r{p+t}\frac{Q_t}{9^t}\pmod {p^2},
\]
where Stirling numbers outside their triangle are zero. To evaluate this sum, use the generating identity
\[
 \sum_{n\ge0}\St nj u^n=u^j\prod_{i=1}^j(1-iu)^{-1}.
\]
It follows inductively from $\St nj=j\St{n-1}j+\St{n-1}{j-1}$, obtained by multiplying the defining falling-factorial expansion by $x$. For $j=p+t$, the first $p$ factors of the denominator reduce to $1-u^{p-1}$ over $\F_p$, the polynomial with constant term one and all nonzero residues as roots. The others reduce to the factors for $t$. Therefore
\[
 \St r{p+t}\equiv\sum_{l\ge0,\ p+l(p-1)\le r}
                 \St{r-p-l(p-1)}{t}\pmod p.
\]
The sum over $t$ can be extended to all $t$ modulo $p$ since $p\mid t!$ for $t\ge p$. This proves \eqref{Ac}. At $r=p$ only $M_0=1$ enters the correction, which proves its nonvanishing.
\end{proof}

For $p=5$, the first omitted weight illustrates the distinction. We have
$S_5(5)=341014$, $M_5=2898/19683$ and $\chi(5)=-1$. The predicted discrepancy is $10/3$ modulo $25$.
\section{The rational deformation}\label{sec:deform}
We now turn to reciprocal weights. The finite transformation below extends the binomial identity at $t=0$ due to MacMahon, in the form of \cite[Theorem~2.1, definition of $f_n(x)$]{Sun}. The deformation retains the full set of poles before reduction.

Set $C_j=\binom{2j}j$, $A_{n,j}=\binom nj\binom{j}{n-j}$ and
$G_j(T)=\prod_{i=1}^j(1-T/i^2)^{-1}$, including $G_0=1$. Throughout, $\binom nk=0$ for $k\notin[0,n]$ when $n$ is a nonnegative integer. 
\begin{lemma}[Rational MacMahon transformation]\label{lem:mac}
For each integer $n\ge0$ one has
\begin{equation}\label{a-mac}
   \mathcal D_n(T)=\sum_{j=\lceil n/2\rceil}^n A_{n,j}C_jG_j(T).
\end{equation}
\end{lemma}
\begin{proof}
In $\sum_k\binom nk^2 z^k=\ct_y((1+y)(1+z/y))^n$, choose $n-j$ copies each of $y$ and $z/y$ to obtain
$\sum_j A_{n,j}z^{n-j}(1+z)^{2j-n}$. Multiplying by $(1+z)^n$ and comparing $z^{n+m}$ gives
\[
 \sum_k\binom nk^2\binom n{k-m}=\sum_j A_{n,j}\binom{2j}{j+m}.
\]
The partial fraction identity
\begin{equation}\label{a-pf}
 \frac{n!}{(1-t)_k(1+t)_{n-k}}
   =\sum_{m=-k}^{n-k}(-1)^m\binom n{k+m}\frac{t}{t+m}
\end{equation}
holds in $\Q(t)$ for $0\le k\le n$. For $m>0$ the derivative at $t=-m$ of the denominator on the left is
\[
 \frac{(k+m)!}{m!}(-1)^{m-1}(m-1)!(n-k-m)!.
\]
The residue is therefore $-m(-1)^m\binom n{k+m}$. Replacing $(k,t)$ by $(n-k,-t)$ proves the same formula for $m<0$, including the sign of the residue under reflection. The term at $m=0$ on the right is $\binom nk$ after cancellation. Both sides vanish at infinity if $n>0$, since $\sum_m(-1)^m\binom n{k+m}=0$. Both are one for $n=0$.

Apply \eqref{a-pf} to each $k$ and sum with weights $\binom nk^2$. The coefficient comparison above, with $m$ replaced by $-m$, changes $\sum_k\binom nk^2\binom n{k+m}$ into $\sum_j A_{n,j}\binom{2j}{j+m}$ by symmetry. For each $j$ the inner sum over $m$ now equals the left side of \eqref{a-pf} at $(n,k)=(2j,j)$, namely $C_jG_j(T)$. This proves \eqref{a-mac}.
\end{proof}

The $1/n$ weight makes the inner sum telescope before any reduction.
\begin{lemma}\label{a-tail}
For each $N\ge1$ one has the exact rational identity
\[
 \sum_{n=1}^N\frac{(-1)^n}{n}\mathcal D_n(T)
 =(-1)^N\sum_{N/2< j\le N}
 \frac{C_j}{j}\binom{j-1}{N-j}\binom NjG_j(T).
\]
\end{lemma}
\begin{proof}
Write $n=j+i$. Since $A_{j+i,j}/(j+i)=\binom{j+i-1}{i}\binom ji/j$, the needed partial sum is
\[
 \sum_{i=0}^M(-1)^i\binom{j+i-1}{i}\binom ji
   =(-1)^M\binom{j-1}{M}\binom{j+M}{M}\quad(0\le M\le j).
\]
For $M>0$ the difference of the right sides at $M,M-1$, divided by the last summand, is $(j^2-M^2)/j^2+M^2/j^2=1$. The initial values are one. The complete sum $M=j$ is zero. Insert $M=\min(j,N-j)$ in \eqref{a-mac}.
\end{proof}

\begin{proof}[Proof of \eqref{a-one}]
Put $N=p-1$ and $j=p-1-k$, $0\le k<h$. There is exactly one multiple of $p$ in $(2j)!$ and none in $j!$. Pairing inverses in $(p-1)!$ and removing its last $r$ factors gives $(p-1-r)!\equiv(-1)^{r+1}/r!\pmod p$ for $0\le r<p$. It follows that
\[
 \frac{C_j}{p}\equiv-\frac{k!^2}{(2k+1)!}.
\]
Indeed $(2j)!/p\equiv-(p-2-2k)!\equiv-1/(2k+1)!$ and $j!\equiv(-1)^{k+1}/k!$. Also
\[
 \binom{j-1}k\equiv(-1)^k\binom{2k+1}k,\quad
 \binom{p-1}j\equiv(-1)^k,\quad 1/j\equiv-1/(k+1).
\]
Multiplying gives $C_j\binom{j-1}k\binom{p-1}j/(pj)\equiv 1/(k+1)^2$.
Define $R_k(T)=\prod_{i=1}^k(1-T/i^2)$. The distinct nonzero squares mod $p$ give $R_h=1-T^h$ and $R_{p-1}=(1-T^h)^2$ modulo $p$. The last $k$ factors of $R_{p-1}$ reduce to $R_k$, so
$G_{p-1-k}\equiv R_k/(1-T^h)^2$. Divide the identity of Lemma~\ref{a-tail} by $p$, substitute these formulas, and use
\[
 \sum_{k=0}^{h-1}\frac{R_k(T)}{(k+1)^2}
  =\frac{1-R_h(T)}{T}\equiv T^{h-1}\pmod p.
\]
All denominator series have invertible constant term, establishing the coefficientwise assertion.
\end{proof}

The reciprocal square has a different source. Introducing a formal variable $x$ first gives all the reciprocal powers modulo $p$ at once.
\begin{lemma}\label{a-two-variable}Let $p$ be an odd prime and $h=(p-1)/2$.
For $j\ge1$ and an indeterminate $x$,
\[
 \sum_{n=j}^{2j}\frac{(-1)^n}{n-x}A_{n,j}
 =\frac{(-x)_j}{(j-x)_{j+1}}.
\]
Consequently, in $\F_p[[T,x]]$,
\[
 \sum_{n=1}^{p-1}\frac{(-1)^n}{n-x}\mathcal D_n(T)
 = \sum_{j=1}^{h} C_j G_j(T)\frac{(-x)_j}{(j-x)_{j+1}}.
\]
\end{lemma}
\begin{proof}
For $n=j+i$ put $P(i)=\binom{j+i}{j}$. The polynomial
$(P(i)-P(x-j))/(i+j-x)$ has degree $j-1$. Its alternating $j$th difference is zero. The remaining sum is $(-1)^j\binom{x}{j}$ times
\[
 \sum_{i=0}^j(-1)^i\binom ji\frac1{j-x+i}=\frac{j!}{(j-x)_{j+1}},
\]
by partial fractions, since the coefficient of $(j-x+i)^{-1}$ on the right is $j!/\prod_{l\ne i}(l-i)=(-1)^i\binom ji$, with $0\le l\le j$, and both sides vanish at infinity. This proves the first equality. In \eqref{a-mac}, all $j>h$ have $p\mid C_j$, and for $j\le h$ the sum is complete since $2j\le p-1$.
\end{proof}

\begin{proof}[Proof of \eqref{a-two}]
In Lemma~\ref{a-two-variable}, $[x](-x)_j/(j-x)_{j+1}=-(j-1)!^2/(2j)!=-1/(j^2C_j)$. Use $G_j-G_{j-1}=T G_j/j^2$ to obtain
\[
 -\sum_{j=1}^h\frac{G_j(T)}{j^2}=-\frac{G_h(T)-1}{T}
 \equiv -\frac{T^{h-1}}{1-T^h}\pmod p.
\]
\end{proof}

\section{The constant coefficient one digit further}\label{sec:harm}
For this section $p>3$, $h=(p-1)/2$ and $b=B_{p-3}$. Put
$\mathcal H_m^{(d)}=\sum_{i=1}^m i^{-d}$ and $\mathcal H_m=\mathcal H_m^{(1)}$. Define
\[
 \mathcal U=\sum_{j=1}^h\frac{\mathcal H_{j-1}}{j^2},\qquad
 \mathcal I=\sum_{j=1}^h\frac{\mathcal H_{2j-1}}{j^2}.
\]
\begin{lemma}\label{harm}
The half sums and the two nested sums satisfy
\[
 \mathcal H_h^{(2)}\equiv7pb/3\pmod {p^2},\qquad
 \mathcal H_h^{(3)}\equiv-2b,\quad \mathcal U\equiv3b/2,\quad \mathcal I\equiv5b/2\pmod p .
\]
\end{lemma}
\begin{proof}
The cubic sum was evaluated in Lemma~\ref{lem:ep}. Multiplication by two permutes the nonzero residues. For $j>h$ we have $(2j-p)^{-2}\equiv (2j)^{-2}+p/(4j^3)\pmod{p^2}$. Thus
\[
 \mathcal H_{p-1}^{(2)}\equiv \tfrac14\mathcal H_{p-1}^{(2)}
      -\tfrac p4\mathcal H_h^{(3)}\equiv
 \tfrac14\mathcal H_{p-1}^{(2)}+\tfrac p2 b\pmod{p^2}.
\]
In the upper half we used $j^{-3}\equiv-(p-j)^{-3}\pmod p$. Pairing $j,p-j$ a second time yields
\[
 2pb/3\equiv \mathcal H_{p-1}^{(2)}
 \equiv 2\mathcal H_h^{(2)}+2p\mathcal H_h^{(3)}\pmod{p^2}.
\]
Solving gives the quadratic sum.

Write $D=\sum_{i<j<p}1/(ij^2)$ with positive indices. To evaluate it, replace $1/(ij^2)$ by $i^{p-2}j^{p-3}$ modulo $p$. Using the Bernoulli difference identity of Lemma~\ref{lem:ep}, we obtain
\[
 \sum_{i=1}^{j-1}i^{p-2}=\frac1{p-1}
 \sum_{l=0}^{p-2}\binom{p-1}l B_l j^{p-1-l}.
\]
Multiply by $j^{p-3}$ and sum over $1\le j<p$. A power sum over $\F_p^\times$ is $-1$ when its exponent is a multiple of $p-1$, zero otherwise, by the geometric sum on a generator. Only the term of exponent $2p-4-l=p-1$, or $l=p-3$, survives, with coefficient $-\binom{p-1}{p-3}B_{p-3}/(p-1)\equiv b$. Thus $D=b$ in $\F_p$. Put $\mathcal U'=\sum_{i<j\le h}1/(i^2j)$. Partitioning $D$ about $h$ and reflecting its upper half gives $D=\mathcal U-\mathcal U'$, as the mixed rectangle contains a factor $\mathcal H_h^{(2)}\equiv0$. On the other hand $\mathcal U+\mathcal U'=\mathcal H_h\mathcal H_h^{(2)}-\mathcal H_h^{(3)}\equiv2b$. Therefore $\mathcal U=3b/2$.

For the last assertion write $D_{UV}$ for the part of $D$ in which the first index has parity $U$ and the second parity $V$, with $E$ even and $O$ odd. Then $D_{EE}=\mathcal U/8$ and $D_{OO}=-\mathcal U'/8$ by reflection. The equality $D_{OE}=D_{EO}$ follows by splitting the product $(\sum_{i\,\mathrm{odd}}1/i)(\sum_{j\,\mathrm{even}}1/j^2)=0$ at $i=j$ and reflecting the triangle with $i>j$ by $(i,j)\mapsto(p-i,p-j)$. Consequently $D_{OE}=(b-(\mathcal U-\mathcal U')/8)/2=7b/16$, and $\mathcal I=4(D_{EE}+D_{OE})=5b/2$. All parity identities here are modulo $p$.

\end{proof}
\begin{proof}[Completion of Theorem~\ref{C}]
Now return to Lemma~\ref{a-tail}. For $j=p-1-k$, $0\le k<h$, the coefficient of $G_j$ in the reflected tail has the exact expression
\begin{equation}\label{a-exacttail}
 c_k=\frac{p}{(p-1-k)^2}\binom{p-1}{k}^{2}\prod_{i=1}^{p-2-2k}(1+p/i).
\end{equation}
Indeed $(2j)!/(p-2-2k)!=p(p-1)!\prod_{i=1}^{p-2-2k}(1+p/i)$, as the $p$ factors span exactly one multiple of $p$. Under reflection $\mathcal H_{p-2-2k}\equiv \mathcal H_{2k+1}\pmod p$. Expanding \eqref{a-exacttail} gives
\[
 \frac{c_k}{p}\equiv\frac{1}{(k+1)^2}
 \left(1+p\left(\frac{2}{k+1}-2\mathcal H_k+\mathcal H_{2k+1}\right)\right)\pmod {p^2}.
\]
Hence the left side of \eqref{first} is
$p \mathcal H_h^{(2)}+p^2(2\mathcal H_h^{(3)}-2\mathcal U+\mathcal I)\equiv-13p^2b/6$ modulo $p^3$.

For \eqref{second} the complete terms $j\le h$ of \eqref{a-mac} give $-\mathcal H_h^{(2)}$ exactly by Lemma~\ref{a-two-variable}. At $j=p-1-k>h$, write $n=j+i$ and $t=k-i$, $0\le t\le k$. Modulo $p$ the remaining inner factor $\sum_{n=j}^{p-1}(-1)^nA_{n,j}/n^2$ becomes, since $\binom{p-1-t}{k-t}\equiv(-1)^{k-t}\binom kt$ and $\binom{p-1-k}{k-t}\equiv(-1)^{k-t}\binom{2k-t}k$,
\[
 J_k=\sum_{t=0}^k(-1)^t\binom kt\binom{2k-t}{k}/(t+1)^2 .
\]
Set $Q(t)=\binom{2k-t}{k}$. Then $Q(-1)=\binom{2k+1}k$ and
$Q'(-1)=-Q(-1)(\mathcal H_{2k+1}-\mathcal H_{k+1})$. The polynomial
$(Q(t)-Q(-1)-(t+1)Q'(-1))/(t+1)^2$ has degree at most $k-2$ and vanishes after taking the alternating $k$th difference (it is zero for $k=0,1$). Partial fractions give
$\sum_t(-1)^t\binom kt/(t+1)=1/(k+1)$ and its squared-denominator analogue $\mathcal H_{k+1}/(k+1)$ by differentiation. It follows that
\[
 \frac{C_j}{p}J_k\equiv-\frac{2\mathcal H_{k+1}-\mathcal H_{2k+1}}{(k+1)^2}\pmod p.
\]
Adding all terms gives $-\mathcal H_h^{(2)}+p(-2\mathcal U-2\mathcal H_h^{(3)}+\mathcal I)\equiv7pb/6$ modulo $p^2$, by Lemma~\ref{harm}.
For $p=5$ the two left sides of \eqref{first} and \eqref{second}, divided by $p^2$ and $p$ respectively, are both $2\bmod5$. Thus even the undeformed sums can be nonzero after removing their guaranteed powers of $p$.
\end{proof}

\section{Reflected Taylor indices}\label{sec:ref}
\begin{proof}[Proof of Theorem~\ref{D}]
For fixed $k$ expand $(i-k)^{2r}$ in the basis of falling factorials in $i$. The coefficients are integers by the binomial theorem and the Stirling expansion. For the falling factorial of degree $b$ the signed sum against $\binom ni$ is zero when $b>n$, since every summand vanishes. For $b\le n$ it equals
\[
 (-1)^b\frac{n!}{(n-b)!}\sum_{l=0}^{n-b}(-1)^l\binom{n-b}l.
\]
Only $b=n$ survives, with value $(-1)^n n!$. This proves the integrality of $K_r$ after division by $n$, and shows that the inner sum vanishes for $n>2r$.

For $s>0$ the coefficient of $t^{2s}$ in \eqref{a-pf}, with $m=i-k$, gives
\[
 d_{n,s}=-\sum_{\substack{0\le k,i\le n\\ i\ne k}}(-1)^{i-k}\binom nk^2\binom ni(i-k)^{-2s}.
\]
The same formula holds at $s=0$ because for each fixed $k$ the signed binomial sum of the factors $\binom ni$ over all $i$ is zero, so the negative of the off-diagonal sum equals the diagonal term. For $1\le n<p$ all nonzero $i-k$ are units at $p$. Since $2(s+r)$ is divisible by $p^{a-1}(p-1)$, Euler's theorem lets us replace $(i-k)^{-2s}$ by $(i-k)^{2r}$ modulo $p^a$. The zero diagonal may then be included, and the finite difference argument removes $n>2r$.

The upper limit $2r<p$ ensures every surviving term is present, and the factors $1/n$ are $p$-integral. This proves the coefficient congruence.
\end{proof}

\begin{corollary}\label{values}
Put $c=\cosh u$. Then
\begin{equation}\label{a-egf}
 \sum_{r\ge1}K_r(X)\frac{u^{2r}}{(2r)!}
 =\log\frac{1+2X(c-1)+\sqrt{1+4X(c-1)+4X^2(c^2-1)}}{2},
\end{equation}
where the square root has constant term one.
At $X=1/8$, the sums $\sum_{n=1}^{p-1} d_{n,s}/(n8^n)$ for the classes $s\equiv-r\pmod{p^{a-1}(p-1)/2}$ for $r=1,2,3,4$ have the respective values
\[
 \frac9{32},\qquad-\frac9{1024},\qquad-\frac{261}{8192},\qquad\frac{7407}{524288}
 \pmod {p^a},\qquad p>2r.
\]
At $X=-1$ all $K_r$ vanish. For every odd prime this and $X=0$ are the only residues at which every deformation vanishes modulo $p$ in the first reciprocal moment.
\end{corollary}
\begin{proof}
For the generating function set $z=e^u$. The exponential kernel of the inner moments is
\[
 (1-z)^n\sum_{k=0}^n\binom nk^2(-1/z)^k
   =(z^{-1}-z)^n P_n((z-1)/(z+1)),
\]
where $P_n(y)=2^{-n}\sum_{k=0}^n\binom nk^2(y-1)^k(y+1)^{n-k}$ is the Legendre polynomial. For completeness, writing $a=(y-1)/2$, $b=(y+1)/2$, this polynomial is the constant term in $v$ of $(y+av+b/v)^n$. Summing the geometric series and retaining equal numbers of $av$ and $b/v$ gives
\[
 \sum_{n\ge0} P_n(y)w^n
 =\sum_{k\ge0}\binom{2k}k\frac{(ab w^2)^k}{(1-yw)^{2k+1}}
 =(1-2yw+w^2)^{-1/2},
\]
because $4ab=y^2-1$. The kernel is even in $u$ by $k,i\mapsto n-k,n-i$ and has zero constant term for $n>0$. After multiplying by $-X^n/n$ and summing, put $y=(z-1)/(z+1)$, $w=X(z^{-1}-z)$. The Legendre generating series, integrated once in $w$, gives
\[
 -\sum_{n\ge1}P_n(y)w^n/n=\log\big((1-yw+\sqrt{1-2yw+w^2})/2\big).
\]
This follows also by differentiation from $\sum_{n\ge0}P_n(y)w^n=(1-2yw+w^2)^{-1/2}$ and equality at $w=0$. Substitution $yw=-2X(c-1)$ gives \eqref{a-egf}.
The first two polynomials are $2X+2X^2$ and $2X-10X^2-48X^3-36X^4$. The four values follow by expanding \eqref{a-egf} to degree eight (equivalently, use the defining finite sums with $n\le8$). At $X=-1$ the radicand is $(2c-1)^2$ and the logarithm is zero. At precision $a=1$ all classes are represented by some $1\le r\le(p-1)/2$. Necessity follows from $K_1(X)=2X(1+X)$.
\end{proof}

\section{Scope and further questions}
The formulas give all powers $n^r$ at a cutoff of length $p$. The first omitted Stirling block explains why a single coefficient $M_r$ does not suffice uniformly in $r$. At fixed precision, \eqref{gen} leaves a finite coefficient extraction depending on $p$. A reduction of its higher terms to short Bernoulli evaluations comparable to Mao's third digit would be useful. The reflected indices in Theorem~\ref{D} are restricted by $2r<p$. This leaves open a uniform expression of bounded length for a fixed small positive $s$, for example $s=2$ at $X=1/8$, as $p$ varies.

\section{Code and reproducibility}
Our Zenodo supplement~\cite{Code} (\href{https://doi.org/10.5281/zenodo.25774925}{10.5281/zenodo.25774925}) contains the code in \texttt{N10/code}.

Run \texttt{python3 verify.py} with Python 3.9 or newer. The program uses exact arithmetic to compare direct sums of binomial cubes with the moment formulas and cutoff corrections for $0\le r\le3p+1$, $5\le p\le101$. It checks the defining products, reflected coefficients and Corollary~\ref{values} for odd primes through $23$. The proofs are independent of these finite tests.

\section*{Provenance statement}
The manuscript combines the authors' material with derivations, writing and computational checks assisted by OpenAI's ChatGPT and Codex. No formal verification, independent human review of this version or absolute priority is claimed.

\end{document}